\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,enumitem,needspace}
\usepackage{graphicx}
\usepackage[hidelinks,hypertexnames=false,pdfauthor={Qiyuan Gu},pdftitle={Todorčević's Open Coloring Axiom is consistent with a large continuum}]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{observation}[theorem]{Observation}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{question}[theorem]{Question}
\Crefname{question}{Question}{Questions}
\Crefname{observation}{Observation}{Observations}

\newcommand{\fs}{\mathrm{fs}}
\newcommand{\OCA}{\mathsf{OCA}}
\title{Todorčević's Open Coloring Axiom\\ is consistent with a large continuum}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We answer a question of Todor\v{c}evi\'c by proving in ZFC that the Open Coloring Axiom can be forced with an arbitrarily large continuum. By Farah's theorem every automorphism of the Calkin algebra is inner in the same extension. We use a countably closed preparation followed by a finite support ccc iteration. For each suitable elementary submodel $W$ we construct countably many cliques in a universal open graph on $3^\omega$. Every set of vertices of uncountable chromatic number with a name in $W$ meets one of these cliques in uncountably many points.
\end{abstract}

\section{Introduction}
An open graph on a separable metric space $X$ is a symmetric, irreflexive open subset of $X^2$. It is countably chromatic if and only if $X$ is a countable union of closed independent sets~\cite[Section~1]{Nee26}. Todor\v{c}evi\'c's Open Coloring Axiom~\cite{Tod89} states the following.

\begin{quote}
\textup{(OCA)} Every open graph on a separable metric space is countably chromatic or contains an uncountable clique.
\end{quote}

The Proper Forcing Axiom implies both OCA and $\mathfrak c=2^{\aleph_0}=\aleph_2$ (see Moore's survey~\cite[Sections~4 and~7]{Moo11}). Todor\v{c}evi\'c~\cite{Tod89} proved that OCA alone implies $\mathfrak b=\aleph_2$, where $\mathfrak b$ is the least size of an unbounded family in $(\omega^\omega,\leq^*)$. He asked whether OCA also determines $\mathfrak c$~\cite{Moo02,Moo21}.

\begin{question}[Todor\v{c}evi\'c]\label[question]{q:oca}
Does OCA imply $\mathfrak c=\aleph_2$?
\end{question}

As Neeman~\cite[Section~1]{Nee26} reports, Farah showed in unpublished notes~\cite{Far95} that OCA for graphs on $\aleph_1$ vertices is consistent with an arbitrarily large continuum. Starting from a Mahlo cardinal, Neeman~\cite[Theorem~1.1]{Nee26} obtained the same conclusion for all spaces of size less than $\mathfrak c$. This leaves graphs on $\mathfrak c$ vertices.

\Needspace{8\baselineskip}
We give a negative answer to \Cref{q:oca}.

\begin{theorem}\label{thm:main}
In ZFC, for every cardinal $\lambda$ there is a set forcing $\mathbb P$ such that
\[
   \mathbb P\Vdash \OCA\ \land\ 2^{\aleph_0}>\max\{\aleph_2,\check\lambda\}.
\]
More precisely, for every cardinal $\delta$ satisfying
\[
      \delta>(2^{\aleph_0})^+,\qquad \delta^{\,2^{\aleph_0}}=\delta
\]
in the ground model, there is a set forcing preserving $\delta$ and forcing $\OCA$ and $2^{\aleph_0}=\check\delta$.
\end{theorem}

In Neeman's construction~\cite[Section~1]{Nee26} the first step reflects uncountable chromatic number to a subgraph on $\aleph_1$ vertices. When $|X|<\mathfrak c$, Neeman can choose a name for $X$ supported on fewer than $\mathfrak c$ coordinates. This leaves room to move a putative countable coloring into the reflecting model while fixing the subgraph. He adds cliques by finite approximations, using almost disjoint sets of indices to ensure that the product satisfies the countable chain condition (ccc).

We work with the induced subgraphs of one open graph on $3^\omega$ (\Cref{sec:prelim}). Our forcing is a countably closed preparation followed by a finite support ccc iteration. A name for a set of vertices may involve cofinally many stages of the iteration. The ccc gives a countable code for a single vertex, so its support is bounded in our iteration of uncountable cofinality.

For each suitable elementary submodel $W$ we add cliques along countably many sequences of vertices. Even if each sequence meets $X$ uncountably often, the corresponding index sets could be disjoint. For each $\dot X\in W$ forced to have uncountable chromatic number we put the same name for a point of $\dot X$ on every sequence at an arbitrarily high common index (\Cref{prop:one}). Finite support leaves an unused factor where the index forms a singleton condition. The generic filters cover these indices, so one clique accounts for uncountably many of them (\Cref{obs:common}).

To choose the vertex name in $W$ we use a restriction of a preparation condition and a countable family of codes, both in $W$. We can then restore the other nodes up to a permutation (\Cref{lem:completion}). At each positive stage, sequences on nodes with the same predecessors agree on a tail. We exclude an interval from the domains of the new sequences to preserve the requirements at later stages.

Abraham, Rubin and Shelah~\cite[Question~11.7]{ARS85} asked the analogous question for $\OCA_{\mathrm{ARS}}$, which asserts that every continuous finite coloring of $[X]^2$ on a separable metric space $X$ of size $\aleph_1$ admits a countable cover of $X$ by homogeneous sets. The two axioms are incomparable over ZFC (see Moore~\cite[Theorem~3]{Moo21} and Notaro~\cite[Section~2.2]{Not26}). Their conjunction implies $\mathfrak c=\aleph_2$ by Moore~\cite{Moo02}, whereas Gilton and Neeman~\cite[Theorem~1.3]{GN22} obtained $\OCA_{\mathrm{ARS}}$ with $\mathfrak c=\aleph_3$.

Moore~\cite[Theorem~2]{Moo21} proved that a ccc forcing adding a real and preserving OCA adds a dominating real. Our construction answers his question about forcing OCA over a model of the Continuum Hypothesis (CH)~\cite[Question~2]{Moo21}.

\begin{corollary}\label[corollary]{cor:moore}
If ZFC is consistent, then in some model of ZFC and CH there is a ccc poset forcing OCA and $\mathfrak c>\aleph_2$.
\end{corollary}
\begin{proof}
We may start with CH by G\"odel's theorem. The countably closed preparation adds no reals and preserves $\omega_1$. Thus CH still holds in its extension, where the remaining iteration is ccc and forces OCA and $\mathfrak c>\aleph_2$.
\end{proof}

In answer to a question of Brown, Douglas and Fillmore~\cite{BDF77}, Phillips and Weaver~\cite{PW07} constructed an outer automorphism of the Calkin algebra under CH, and Farah~\cite[Theorem~1]{Far11} proved that OCA makes every automorphism inner. Farah's theorem and \Cref{thm:main} give the following.

\begin{corollary}\label[corollary]{cor:calkin}
If ZFC is consistent, then so is ZFC together with $2^{\aleph_0}>\aleph_2$ and the assertion that every automorphism of the Calkin algebra $\mathcal B(H)/\mathcal K(H)$ of a separable infinite-dimensional Hilbert space $H$ is inner. The continuum can be arbitrarily large.
\end{corollary}

The public repository \url{https://github.com/FireflySentinel/open-coloring-axiom} contains a Lean formalization of the proof.

\section{Forcing with finite cliques}\label{sec:prelim}

We use the incompatibility graph $G$ on $Z=3^\omega$, with $2$ denoting an undefined value. Thus $x\,G\,y$ if $\{x(n),y(n)\}=\{0,1\}$ for some $n$. This graph is open and $2^\omega$ is a clique.

For the universal graph theorem on Cantor space see Geschke~\cite[Theorem~8.1]{Ges13}. For an open graph $U$ on a separable metric space $X$, an induced embedding into $G$ can be given explicitly. Enumerate the pairs $(B_n,C_n)$ from a countable base containing $\varnothing$ with $B_n\times C_n\subseteq U$, allowing repetitions. The image of $x$ is the partial function with zero set $\{n:x\in B_n\}$ and one set $\{n:x\in C_n\}$. Irreflexivity makes these sets disjoint, the pairs $(B_n,\varnothing)$ give injectivity, and the rectangles cover $U$.

\Needspace{9\baselineskip}
A given vertex need not extend a finite clique. In an infinite product with finite support it can start a clique in an unused factor. For a fixed graph on $\omega_1$ this gives the countable cover by generic cliques in~\cite[Section~4.2]{GN22} with constant edge color preassigned.

For $t\in L$ let $w_t=(w_{t,\xi})_{\xi\in E_t}$ be a partial sequence in $Z$ with domain $E_t\subseteq\omega_1$. With finite cliques ordered by reverse inclusion, we use the finite support product
\begin{equation}\label{eq:cliques}
 K_t=\{a\in[E_t]^{<\omega}:(\forall \xi\ne\xi'\in a)\
        w_{t,\xi}\,G\,w_{t,\xi'}\},\qquad
 \mathbb K(L)=\prod_{t\in L}^{\fs} K_t .
\end{equation}
Fix distinct $t_n\in L$, $n<\omega$, before forcing. For $\xi\in\bigcap_n E_{t_n}$ any condition extends by assigning $\{\xi\}$ to some $t_n$ outside its support (\Cref{fig:common-indices}(a)). Thus the unions $U_t\subseteq E_t$ of the respective generic filters satisfy
\begin{equation}\label{eq:cover}
           \bigcap_{n<\omega} E_{t_n}\ \subseteq\
           \bigcup_{n<\omega}U_{t_n}.
\end{equation}
For $X\subseteq Z$ in this or a further extension, \eqref{eq:cover} yields
\[
 B_X=\Bigl\{\xi\in\bigcap_{n<\omega}E_{t_n}:
               (\forall n<\omega)\ w_{t_n,\xi}\in X\Bigr\},
 \qquad B_X\subseteq\bigcup_{n<\omega}U_{t_n}.
\]

\begin{figure}[!ht]
\centering
\includegraphics[width=.95\linewidth]{oca-common-indices.pdf}
\caption{(a) The extension adds $\{\xi\}$ at $t_1$ only. (b) A dot means $\xi\in U_{t_n}$. The framed column shows $\xi_1\in U_{t_0}\cap U_{t_2}$. The shaded row gives two vertices of the same clique.}
\label{fig:common-indices}
\end{figure}

\begin{observation}\label[observation]{obs:common}
If $B_X$ is uncountable, then for some $n<\omega$ the clique $\{w_{t_n,\xi}:\xi\in U_{t_n}\}$ meets $X$ in uncountably many points.
\end{observation}
\begin{proof}
The countable cover gives an uncountable $B_X\cap U_{t_n}$. By directedness any two of its distinct indices occur in one condition at $t_n$, so their vertices are adjacent and hence distinct.
\end{proof}

\Needspace{5\baselineskip}
\section{The forcing}\label{sec:forcing}

In $V$ put $\mu=2^{\aleph_0}$, $\theta=\mu^+$ and fix $\delta>\theta$ with $\delta^\mu=\delta$. We define the preparation $C_\alpha$ and the finite support iteration $S_\alpha$ simultaneously for $\alpha\leq\theta$. Both run through the stages $\gamma<\alpha$. Each $C_\alpha$-generic filter $H_\alpha$ determines $S_\alpha$ in $V[H_\alpha]$ (\Cref{fig:forcing}). The full forcing is $\mathbb P=C_\theta*\dot S_\theta$.

\begin{figure}[!ht]
\centering
\includegraphics[width=.88\linewidth]{oca-forcing.pdf}
\caption{The preparation and the finite support iteration. For $t\in D(\gamma)$ and $\xi\in E_t$, $w_{t,\xi}$ is an $S_\gamma$-name for a vertex. The values of these names determine $\mathbb K_\gamma$ by \eqref{eq:cliques}.}
\label{fig:forcing}
\end{figure}

We write $q\leq p$ if $q$ extends $p$. For forcing terminology see Jech~\cite[Chapters~14--16]{Jec03}.

\subsection{Coordinates, names and the iteration}\label{sec:names}

Write $D(\gamma)$ for the nodes at stage $\gamma$ and $D_{<\alpha}=\bigcup_{\gamma<\alpha}D(\gamma)$. In $V$ take $\delta$ Cohen nodes at stage zero with $A_t=\varnothing$. For $0<\gamma<\theta$ put
\[
 D_\gamma(A)=\{(\gamma,A,i):i<\omega_1\},\qquad
 D(\gamma)=\bigcup_A D_\gamma(A),
\]
where $A$ ranges over downward closed subsets of $D_{<\gamma}$ of size at most $\mu$. The predecessors of $t=(\gamma,A,i)$ form the set $A_t=A$. A downward closed set contains all predecessors of its members.

We use finite partial functions $s$ on $D_{<\alpha}$ with finite binary strings at Cohen nodes and finite subsets of $\omega_1$ elsewhere. Only nonempty values are recorded, so $\operatorname{dom}(s)=\operatorname{supp}(s)$. Extensions lengthen strings and enlarge sets. We write $S[J]$ for the conditions in $S_\alpha$ supported on $J$.

A countable set $c$ of pairs $(n,s)$, with $n<\omega$ and $s$ any such function, codes the real $\{n:\exists s\in g\,((n,s)\in c)\}$ in the $S_\alpha$-generic extension by $g$. Such codes suffice for ccc forcing by the nice name lemma~\cite[Lemmas~8.12 and~8.14]{GesNotes}. We code points of $Z$ and closed sets in its finite powers by reals, with fixed defaults for malformed codes. A code is \emph{on} $J$ if its support $\bigcup_{(n,s)\in c}\operatorname{dom}(s)$ is contained in $J$.

The first stage is $\operatorname{Add}(\omega,\delta)$. For $0<\gamma<\alpha$ and $t\in D(\gamma)$, $H_{\gamma+1}$ supplies a partial sequence $w_t$ of point codes on $A_t$ with domain $E_t\subseteq\omega_1$. The values of these codes in the $S_\gamma$-extension determine $\mathbb K_\gamma=\mathbb K(D(\gamma))$ by \eqref{eq:cliques}. A finite partial function $s$ as above belongs to $S_\alpha$ precisely when for every $0<\gamma<\alpha$ and $t\in D(\gamma)\cap\operatorname{dom}(s)$,
\[
             s\restriction\gamma\Vdash_{S_\gamma}s(t)\in\dot K_t .
\]
This dense presentation~\cite[Remark~2.2]{GN22} uses upward closed subsets of ground model orders as in~\cite[Section~2.3]{GS14}.

\subsection{Finite powers and sections}\label{sec:powers}

In the $\Delta$-system argument for \Cref{prop:ccc}, a finite tuple records the vertices of a condition in the common factors. Coordinatewise adjacency will imply compatibility. We therefore need the sequences to avoid closed independent sets in finite powers of $G$.

For a nonempty finite $d\subseteq\omega$, write $x\,G^d\,y$ if $x_j\,G\,y_j$ for all $j\in d$, and let $\mathcal I_d$ consist of the closed $G^d$-independent subsets of $Z^d$. For $d=\{j\}$ we identify $x$ with $x_j$ and relabel $j$ as $0$ in every code, including those obtained by taking sections.

When a tuple required to avoid $F\in\mathcal I_d$ is added in two steps, the second subtuple must avoid the section $F[y]=\{z:y\cup z\in F\}$ at the first subtuple $y$. Such a section need not be independent. For example, $\{a\}\times Z$ is $G^2$-independent and its section at $a$ is $Z$. We use the following form of the rectangle argument in~\cite[proof of Theorem~11.2, Subclaim~1.2]{Tod11}, first for sections and later for pairs of compatible conditions.

\Needspace{7\baselineskip}
\begin{lemma}\label[lemma]{lem:sections}
Fix a nonempty finite $e\subseteq\omega$. Let $R\subseteq Y^2$ be a countable union of rectangles $U\times V$. Suppose $T\subseteq Z^e\times Y$ contains no two elements $(x,u),(x',v)$ with $x\,G^e\,x'$ and $u\,R\,v$. For each rectangle in the cover put
\begin{equation}\label{eq:projection}
 D_{U,V}(T)=\{x:T[x]\cap U\ne\varnothing,\ T[x]\cap V\ne\varnothing\},
 \qquad T[x]=\{u:(x,u)\in T\}.
\end{equation}
Then $\overline{D_{U,V}(T)}\in\mathcal I_e$, and $T[x]^2\cap R\ne\varnothing$ precisely when $x$ belongs to some $D_{U,V}(T)$.
\end{lemma}
\begin{proof}
Adjacent points of $D_{U,V}(T)$ would extend through $U$ and $V$ to a forbidden pair in $T$. Independence passes to the closure by openness of $G^e$. The cover gives the equivalence.
\end{proof}

For $\varnothing\ne e\subsetneq d$, view $F\in\mathcal I_d$ as a subset of $Z^e\times Z^{d\setminus e}$ and cover $G^{d\setminus e}$ by all products of basic clopen boxes contained in it. Write $D_{e,U,V}(F)$ for \eqref{eq:projection}. It is already closed, being the intersection of two projections of compact sets. Thus $D_{e,U,V}(F)\in\mathcal I_e$, and avoiding all these sets makes $F[y]$ independent.

Closed sets are coded by trees of finite strings, interpreted by their branches in the current model. We also allow expressions obtained by \eqref{eq:projection} and sections at tuples of point codes, with support the union of the supports of the arguments. At each step a nonindependent set is read as $\varnothing$. Restriction and compact projection give tree codes for these operations. Meeting a basic box and containing an edge are $\Sigma^1_1$ properties of a tree code, hence absolute by Mostowski's theorem~\cite[Theorem~17.5]{Mil95}.

\subsection{The preparation}\label{sec:preparation}

The nodes in $D_\gamma(A)$ index distinct factors of $\mathbb K_\gamma$. To assign the same vertex name to many of them at once, we allow a tuple in (ii) to use each pair $(A,\xi)$ only once.

At countably many positive stages $\gamma<\alpha$, a condition $p\in C_\alpha$ specifies
\[
 T^p_\gamma\subseteq D(\gamma),\qquad \ell^p_\gamma<\omega_1,\qquad
 (w^p_t:t\in T^p_\gamma),\qquad \mathcal F^p_\gamma .
\]
Here $T^p_\gamma$ is countable and $\ell^p_\gamma$ is the height. Each $w^p_t=(w^p_{t,\xi})_{\xi\in E^p_t}$ is a partial sequence of point codes on $A_t$ with domain $E^p_t\subseteq\ell^p_\gamma$. The countable family $\mathcal F^p_\gamma$ consists of codes on $D_{<\gamma}$ for members of $\mathcal I_d$, with $d$ varying. It is closed under $D_{e,U,V}$ and sections on nonempty proper subsets of the coordinates at tuples of point codes from this entry. These operations preserve countability. Missing stages are empty of height zero.

An extension $q\leq p$ satisfies $T_\gamma^p\subseteq T_\gamma^q$, $\mathcal F_\gamma^p\subseteq\mathcal F_\gamma^q$ and $\ell^p_\gamma\leq\ell^q_\gamma$ at every stage. For $t\in T^p_\gamma$ we require $w^q_t\restriction\ell^p_\gamma=w^p_t$ as partial functions, so $E^q_t\cap\ell^p_\gamma=E^p_t$. On $[\ell^p_\gamma,\ell^q_\gamma)$ we impose two further requirements.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item If $t,t'\in T^p_\gamma$ and $A_t=A_{t'}$, then $w^q_t$ and $w^q_{t'}$ agree as partial functions on this interval.
\item For $F\in\mathcal F^p_\gamma$ coding a member of $\mathcal I_d$, take $t_j\in T^p_\gamma$ and $\xi_j\in E^q_{t_j}\cap[\ell^p_\gamma,\ell^q_\gamma)$ for $j\in d$. Whenever the pairs $(A_{t_j},\xi_j)$ are distinct, $z=(w^q_{t_j,\xi_j})_{j\in d}$ must satisfy
\begin{equation}\label{eq:avoid}
 q\restriction\gamma\Vdash_{C_\gamma}
       1_{S_\gamma}\Vdash z\notin F .
\end{equation}
\end{enumerate}
In \eqref{eq:avoid} we identify codes with their names. For $t\in T^q_\gamma\setminus T^p_\gamma$ the initial partial sequence is arbitrary.

\Needspace{5\baselineskip}
For transitivity, suppose $r\leq q\leq p$ and a tuple in (ii) meets both new intervals. Its subtuple $y$ on the first interval, indexed by $e$, avoids every $D_{e,U,V}(F)$ by (ii) for $q\leq p$. By \Cref{lem:sections}, the code in $\mathcal F_\gamma^q$ for $F[y]$ denotes the actual section. Applying (ii) for $r\leq q$ to the remaining entries gives \eqref{eq:avoid}.

\Needspace{9\baselineskip}
\begin{lemma}\label[lemma]{lem:preparation}
For $\gamma\leq\alpha\leq\theta$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item If $p\in C_\alpha$ and $b\leq p\restriction\gamma$ in $C_\gamma$, then $b\cup(p\restriction[\gamma,\alpha))$ extends $p$ in $C_\alpha$.
\item The projection $p\mapsto p\restriction\gamma$ makes $C_\gamma$ a complete suborder of $C_\alpha$, with $p\restriction\gamma$ a reduction of $p$.
\item Every decreasing $\omega$-sequence in $C_\alpha$ has its coordinatewise union as greatest lower bound. In particular $C_\alpha$ adds no countable sequences of elements of $V$.
\item In $V[H_\alpha]$, if $Q\subseteq S_\gamma$ is ccc, then every $Q$-name for a real has a code in $V$.
\end{enumerate}
\end{lemma}
\begin{proof}
In (i) the heights at and above $\gamma$ stay fixed. This gives (ii) by the restriction criterion~\cite[Section~2.1]{GS14}.

For (iii) take coordinatewise unions and suprema of heights. Closure under the finitary operations is preserved. By induction on the stage, the union extends each term since every tuple in (ii) occurs at a later term. Conversely, the nodes and code in any instance of (i) or (ii) for a common extension occur together in one term, whose interval contains the required one.

For (iv) apply (iii) to a nice name as in \Cref{sec:names}, a countable set of pairs of integers and finite partial functions in $V$~\cite[proof of Claim~4.12]{Nee26}.
\end{proof}

For $\gamma\leq\alpha$ put $H_\gamma=H_\alpha\cap C_\gamma$. We may add nodes and codes at fixed height and raise heights without enlarging domains. Thus for $0<\gamma<\alpha$ each $t\in D(\gamma)$ receives the partial sequence $w_t=\bigcup\{w^p_t:p\in H_{\gamma+1},\ t\in T^p_\gamma\}$. If $p\in H_{\gamma+1}$ and $t,t'\in T^p_\gamma$ have $A_t=A_{t'}$, then $w_t,w_{t'}$ agree on $[\ell^p_\gamma,\omega_1)$ by (i).

\section{Suborders and chain conditions}\label{sec:chain}

\begin{lemma}\label[lemma]{lem:factor}
In $V[H_\alpha]$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item At $\gamma\leq\alpha$ the order $S_\gamma$ and the $S_\gamma$-forcing statements in \eqref{eq:avoid} agree with those computed in $V[H_\gamma]$.
\item For downward closed $J\subseteq D_{<\alpha}$ the order $S[J]$ is complete in $S_\alpha$ and $s\restriction J$ is a reduction of $s$.
\item If $J$ is downward closed, $\beta<\alpha$, $D_{<\beta}\subseteq J$ and $L\subseteq D(\beta)\setminus J$, then
\begin{equation}\label{eq:factor}
                S[J\cup L]\simeq B*\dot K,\qquad
                B=S[J],\quad K=\prod_{t\in L}^{\fs}K_t
\end{equation}
for $\beta>0$. At $\beta=0$ take the Cohen product on $L$ for $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), a filter generic for a common order over the larger model is generic over the smaller one and gives the same value to each common code. Adjacency in \eqref{eq:cliques} and membership in \eqref{eq:avoid} are absolute by \Cref{sec:powers}. Induction gives (i) since the preparation fixes $E_t$ and supports are bounded at limits.

For (ii), well-order the nodes by stage, breaking ties arbitrarily. The $A_t$ form a memory template~\cite[Section~3]{GS14}, since $s\in A_t$ implies $A_s\subseteq A_t$. Inductively, for $t\in D(\gamma)$ with $\gamma>0$, the restriction lemma~\cite[Lemma~3.4]{GS14} makes $S[A_t]$ complete in $S_\gamma$. The codes $w_{t,\xi}$ are on $A_t$, so $\dot K_t$ is an $S[A_t]$-name for an upward closed subset of $([\omega_1]^{<\omega},\supseteq)$. Earlier factors at $\gamma$ do not affect membership in $\dot K_t$~\cite[Fact~2.7(1)]{GS14}. Thus the restriction lemma applies throughout and gives (ii).

For (iii), $J$ and $D_{<\beta}\cup L$ intersect in $D_{<\beta}$. By the quotient lemma~\cite[Lemma~3.8]{GS14}, the quotient over $B$ is equivalent to the product on $L$ over $S_\beta$. Concretely, $b\in B$ forces a finite assignment $a$ on $L$ to belong to the product exactly when $b\restriction\beta$ does. No node in $J$ depends on $L$, so $(b,a)$ corresponds to the condition $b\cup a$ in \eqref{eq:factor}, also for Cohen strings at $\beta=0$.
\end{proof}

In $V[H_\alpha]$, fix $0<\gamma<\alpha$, a finite $T\subseteq D(\gamma)$ and a ground model code $F$ on $D_{<\gamma}$ for a member of $\mathcal I_d$. There is a $\tau<\omega_1$ such that whenever $t_j\in T$, $\xi_j\in E_{t_j}\setminus\tau$ for $j\in d$ and the pairs $(A_{t_j},\xi_j)$ are distinct,
\begin{equation}\label{eq:tail}
          1_{S_\gamma}\Vdash (w_{t_j,\xi_j})_{j\in d}\notin F .
\end{equation}
For the unary case on a single sequence see Neeman~\cite[Claim~4.10]{Nee26}. Here $\tau$ is the height at $\gamma$ of a condition in $H_{\gamma+1}$ listing $T$ and $F$. An extension in the filter reaching past the tuple gives \eqref{eq:avoid}. For these fixed codes the inner forcing statement holds in $V[H_\gamma]$ and hence in $V[H_\alpha]$ by \Cref{lem:factor}(i).

\begin{proposition}\label[proposition]{prop:ccc}
For every $\alpha\leq\theta$, $C_\alpha$ forces that $S_\alpha$ is ccc.
\end{proposition}

\begin{proof}
Work in $V[H_\alpha]$ and induct through the stages of $S_\alpha$. The Cohen product is ccc, and the limit step follows from the finite support iteration theorem of Solovay and Tennenbaum~\cite{ST71}.

At a positive stage $\gamma$, suppose that in the $S_\gamma$-extension there is an uncountable antichain in $\mathbb K_\gamma$. For its members $s$ apply the $\Delta$-system lemma to the finite sets
\[
 \operatorname{supp}(s)\ \sqcup\ \{(A_t,\xi):t\in\operatorname{supp}(s),\ \xi\in s(t)\}.
\]
Let $T\sqcup P$ be the root. Only factors in $T$ can prevent compatibility. Pass to an uncountable subfamily fixing $\{(A_t,\xi):\xi\in s(t)\}\cap P$ for each $t\in T$. Choose $\tau<\omega_1$ so that $w_t,w_{t'}$ agree on $[\tau,\omega_1)$ whenever $t,t'\in T$ and $A_t=A_{t'}$. Discard conditions using a pair $(A_t,\xi)\notin P$ with $t\in T$ and $\xi<\tau$. There are countably many such pairs, each in at most one condition.

For each $s$ enumerate the distinct remaining pairs outside $P$ in factors of $T$ as $(A_j,\xi_j)$, $j<d$. On an uncountable subfamily fix $d$, the $A_j$ and the sets $T_j=\{t\in T:A_t=A_j,\ \xi_j\in s(t)\}$. If $d=0$, any two conditions are compatible. Otherwise put $x_j=w_{t,\xi_j}$ for any $t\in T_j$. This is well defined by the choice of $\tau$. By openness and second countability~\cite[proof of Lemma~4.11]{Nee26}, uncountably many tuples lie in a basic box $\prod_{j<d}V_j$ with $V_j\times V_k\subseteq G$ whenever $j\ne k$ and $T_j\cap T_k\ne\varnothing$. In a union of two conditions, edges involving $P$ already occur in one of them. The box gives the cross edges for $j\ne k$, so $G^d$-adjacent tuples would give compatible conditions.

The closure of these tuples therefore belongs to $\mathcal I_d$ and has an $S_\gamma$-code in $V$ by induction and \Cref{lem:preparation}(iv). With $t_j\in T_j$, \eqref{eq:tail} puts all but countably many tuples outside this closure, since each pair outside $P$ occurs in at most one condition.
\end{proof}

\begin{lemma}\label[lemma]{lem:theta}
The forcing $C_\theta$ is $\theta$-cc.
\end{lemma}
\begin{proof}
For Neeman's criterion on countable partial functions~\cite[Definition~3.44(2) and Remark~3.45]{Nee26}, record each height at its stage and each sequence at its node on the disjoint union of stages and nodes. Values can be coded in $\mu$ since $|A_t|\leq\mu$ and $\mu^\omega=\mu$. Agreement on the common domain gives compatibility by union and closure under \eqref{eq:projection} and sections. At common stages the heights agree, so the interval in (i) and (ii) is empty.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

After the preparation we view $\mathbb P$-names as $S_\theta$-names. In $V$, for sufficiently large regular $\chi$, take $W\prec H(\chi)$ containing $\mu,\theta,\delta$, the sequence $(D(\gamma))_{\gamma<\theta}$, the coding of names and the forcing construction, with the forcing relations as predicates. Since $\mu^\omega=\mu$, we may require $|W|=\mu$, $\mu+1\subseteq W$ and $W^\omega\subseteq W$. Put
\[
 \kappa=W\cap\theta,\qquad I=W\cap D_{<\theta}.
\]
Every set in $W$ of size at most $\mu$ is contained in $W$~\cite[Claims~3.6--3.8]{Sou11}. Applied to ordinals, predecessor sets and the sets $D_\gamma(A)$, this makes $\kappa<\theta$ a limit ordinal and $I\subseteq D_{<\kappa}$ downward closed, with $D_\gamma(A_t)\subseteq I$ for $t\in I\cap D(\gamma)$, $\gamma>0$. Fix
\[
 t_n=(\kappa,I,n),\qquad n<\omega .
\]

\begin{proposition}\label[proposition]{prop:one}
Suppose $\dot X\in W$ and $1_{\mathbb P}$ forces that $\dot X\subseteq Z$ is not countably chromatic. Then $C_\theta$ forces that for unboundedly many $\xi<\omega_1$,
\begin{equation}\label{eq:one}
        \xi\in\bigcap_{n<\omega} E_{t_n}
        \qquad\text{and}\qquad
        1_{S_\theta}\Vdash (\forall n<\omega)\ w_{t_n,\xi}\in\dot X .
\end{equation}
\end{proposition}

\begin{proof}[Proof of \Cref{thm:main} assuming \Cref{prop:one}]
For any $\mathbb P$-name $\dot X\in W$, elementarity gives a name $\dot Y\in W$ that agrees with $\dot X$ whenever $\dot X$ is a subset of $Z$ of uncountable chromatic number, and has value $Z$ otherwise. Since $2^\omega$ is a clique, \Cref{prop:one} applies to $\dot Y$. In the final extension let $X,Y$ be the values of these names. The indices in \eqref{eq:one} for $\dot Y$ belong to $B_Y$ and form an uncountable set since $S_\theta$ preserves $\omega_1$. The sequence $(t_n)_{n<\omega}$ was fixed before forcing with $\mathbb K_\kappa$, so one of the cliques meets $Y$ in uncountably many vertices by \Cref{obs:common}. This applies to $X$ whenever $X\subseteq Z$ has uncountable chromatic number, since then $X=Y$. Every name belongs to some such $W$, so \Cref{sec:prelim} gives OCA.

By \Cref{lem:preparation}(iii) and \Cref{lem:theta}, $C_\theta$ preserves $\omega_1$ and all cardinals at least $\theta$. The ccc iteration preserves all remaining cardinals and adds $\delta$ distinct Cohen reals at stage zero. Thus $\mathfrak c\geq\delta>\theta\geq\aleph_2$. In $V$ each of the $\theta$ stages has at most $\delta$ nodes by induction, since $\delta^\mu=\delta$ bounds the number of predecessor sets. Hence there are at most $\delta$ finite partial functions as in \Cref{sec:names} and $\delta^{\aleph_0}=\delta$ countable codes for reals~\cite[Lemma~8.14]{GesNotes}. These suffice by \Cref{prop:ccc} and \Cref{lem:preparation}(iv), so $\mathfrak c=\delta$. For any prescribed $\lambda$, the choice $\delta=2^{\max\{\lambda,\theta\}}$ in $V$ satisfies $\delta>\max\{\lambda,\theta\}$ and $\delta^\mu=\delta$.
\end{proof}

For the proof of \Cref{prop:one}, we want to choose in $W$ a vertex name and a condition forcing its value into $\dot X$. If $p\in C_\theta$ lists a node outside $W$, no condition in $W$ extends $p$. The next lemma lets us omit these nodes while choosing the vertex and restore them afterwards, up to a permutation.

A permutation $\pi$ is arbitrary on Cohen nodes and maps each $D_\gamma(A)$ bijectively onto $D_\gamma(\pi A)$. This rearrangement~\cite[Definitions~2.3--2.4]{GN22} preserves code values under transport of the generic, hence inductively membership in \eqref{eq:cliques} and the forcing relation in \eqref{eq:avoid}. It acts by automorphisms on $C_\alpha$ and identifies $S_\alpha$ computed from $H_\alpha$ with the order computed from $\pi H_\alpha$.

Fix $\alpha\leq\theta$. For the lemma, $I$ may be any downward closed subset of $D_{<\alpha}$ such that each $D_\gamma(A)$ with $0<\gamma<\alpha$ is contained in $I$ or disjoint from it. A permutation of an initial segment fixing $I$ there extends to one fixing $I$ pointwise, since the predecessors of each node in $I$ stay fixed. On a set $D_\gamma(A)$ disjoint from $I$ we may prescribe countably many distinct images in $D_\gamma(\pi A)$ and extend to a bijection.

Let $M\prec H(\chi)$ be countable, containing $\alpha,I$ and the construction, again with the forcing relations as predicates. From any $g_0\in M\cap C_\alpha$ take a decreasing sequence $(g_i)_{i<\omega}$ in $M\cap C_\alpha$ meeting all dense sets in $M$. By \Cref{lem:preparation}(iii) we may put
\[
 \eta=M\cap\omega_1,\qquad h=\bigwedge_i g_i .
\]
At every positive stage $\gamma\in M\cap\alpha$, $h$ has height $\eta$ and lists exactly the nodes in $M\cap D(\gamma)$. Its family $\mathcal F^h_\gamma$ consists of all codes in $M$ on $D_{<\gamma}$ for members of the $\mathcal I_d$. Indeed, listing a given node or code and exceeding a given height are dense requirements, and every countable set in $M$ is contained in $M$. Elsewhere $h$ is empty.

For any downward closed $A\subseteq D_{<\alpha}$ containing each $D_\gamma(B)$ it meets, let $h[A]$ have all heights of $h$, the sequences at nodes in $A$, and at each $\gamma$ the codes in $\mathcal F^h_\gamma$ supported by $A\cap D_{<\gamma}$. Downward closure ensures that the operations on codes preserve this support. Thus $h[A]$ is a condition and $h\leq h[A']\leq h[A]$ for such $A\subseteq A'$.

\begin{lemma}\label[lemma]{lem:completion}
For every $p\leq h[I]$ there are $q\leq p$ and a permutation $\pi$ fixing $I$ pointwise such that $q\leq\pi h$.
\end{lemma}

We prove the lemma in \Cref{sec:amalgamation}.

\begin{proof}[Proof of \Cref{prop:one}]
Returning to $I=W\cap D_{<\theta}$, fix $p\in C_\theta$ and $\xi_0<\omega_1$. We use \Cref{lem:completion} at length $\alpha=\kappa+1$ with $I$ replaced by
\[
 I^*=I\cup D_\kappa(I).
\]
Take $M$ containing these parameters, $\xi_0$ and $g_0=p\restriction\alpha$. Then $\eta>\xi_0$ and $T_\kappa^{h[I^*]}=M\cap D_\kappa(I)$ contains every $t_n$. Put
\[
 b=h[I^*]\restriction\kappa,\qquad
 \mathcal U=\{F\in\mathcal F_\kappa^{h[I^*]}:F\text{ codes a member of }\mathcal I_1\}.
\]
All stages of $b$ are below $\kappa$ and all nodes in $b$ and $\mathcal U$ lie in $I$. Hence $b,\mathcal U\in W$ by countable closure of $W$.

Viewing $b$ as a condition in $C_\theta$, we can choose $r\leq b$ and a point code $y$ with
\begin{equation}\label{eq:membership}
        r\Vdash_{C_\theta}
        1_{S_\theta}\Vdash y\in\dot X\setminus\bigcup\mathcal U .
\end{equation}
Indeed, $1_{S_\theta}$ forces that the countably many independent sets in $\mathcal U$ do not cover $\dot X$. The maximum principle, \Cref{prop:ccc} and \Cref{lem:preparation}(iv) give a point name whose code we may decide below $b$. By elementarity we can take $r,y\in W$. Their countable supports lie in $W$, so $r\in C_\kappa$ and both use only nodes in $I$. By \Cref{lem:preparation}(ii), \Cref{lem:factor}(i)--(ii) and absoluteness of membership in coded closed sets, the avoidance in \eqref{eq:membership} descends to the prefix. Thus
\[
                r\Vdash_{C_\kappa} 1_{S_\kappa}\Vdash y\notin\bigcup\mathcal U.
\]

By \Cref{lem:preparation}(i) we can replace $h[I^*]\restriction\kappa$ by $r$. At $\kappa$ we raise the height to $\eta+1$, assign $y$ at $\eta$ to every $t\in M\cap D_\kappa(I)$ and close the code family. Since all pairs $(A_t,\eta)$ equal $(I,\eta)$, rule (ii) applies only for $|d|=1$, precisely to the codes in $\mathcal U$ by \Cref{sec:powers}.

By \Cref{lem:completion} a further extension $q$ satisfies $q\leq\pi h$ with $\pi$ fixing $I^*$ pointwise. Then $\pi^{-1}q\leq h\leq p\restriction\alpha$. Since $\pi$ fixes $r,y$ and every $t_n$, $\pi^{-1}q$ extends $r$ and has entry $y$ at each $(t_n,\eta)$. Appending the tail of $p$ by \Cref{lem:preparation}(i) now gives \eqref{eq:one} at $\eta$ by \eqref{eq:membership}.
\end{proof}

\section{Closed independent sets in forcing extensions}\label{sec:pair}

Restoring a node in \Cref{lem:completion} can add a code $F$ at a stage where a tuple $z$ is already present. We find an interval that every condition forcing $z\in F$ must use, then compare the forcing relations before and after excluding it from the domains $E_t$.

For a forcing $Q$, a name $F$ for a member of $\mathcal I_d$ and $a\in Q$, write
\begin{equation}\label{eq:trace}
         P_a^Q(F)=\{x\in Z^d:a\Vdash_Q\check x\in F\}.
\end{equation}
This is a closed independent set in the ground model space $X=Z^d$. The closed-set argument in~\cite[proof of Lemma~14.4]{Mil95} works for any $Q$. Independence follows from~\cite[Claim~2.4]{CZ15} for $\dot A=F\cap\check X$, the open relation $s_0\,G^d\,s_1$ on $X^\omega$ and the principal filter generated by $a$ in the Boolean completion. Since $F$ is closed, $x\in P_a^Q(F)$ exactly when $a$ forces $\dot A$ to meet every basic neighborhood of $x$.

For countable $Q$, the covering theorem for $\sigma$-centered forcings~\cite[Theorems~2.1 and~2.3]{CZ15} and passage to closures give a countable ground model family in $\mathcal I_d$ forced to cover $F\cap\check X$.

Let $K$ be a ccc product as in \eqref{eq:cliques} on a countable set $L$. We identify each condition with its finite set of pairs $(t,\xi)$.

\Needspace{9\baselineskip}
\begin{lemma}\label[lemma]{lem:pair}
Let $F$ be a $K$-name for a member of $\mathcal I_d$. For each finite $p\subseteq L\times\omega_1$ there is a countable family $\Gamma(p,F)\subseteq\mathcal I_d$ such that
\begin{equation}\label{eq:overlap}
 a,b\text{ compatible},\quad a\cap b=p
 \quad\Longrightarrow\quad P_a^K(F)\cap P_b^K(F)\subseteq\bigcup\Gamma(p,F).
\end{equation}
For any such families, if $\eta<\omega_1$ and $x\in Z^d$ misses $\bigcup\Gamma(p,F)$ for every finite $p\subseteq L\times\eta$, some $\tau\in(\eta,\omega_1)$ satisfies, for all $a\in K$,
\begin{equation}\label{eq:gap}
        x\in P_a^K(F)\quad\Longrightarrow\quad
        (\exists (t,\xi)\in a)\ \eta\leq\xi<\tau .
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that \eqref{eq:overlap} holds. In $A_x=\{a\in K:x\in P_a^K(F)\}$ take a maximal family of pairwise incompatible conditions. It is countable by the ccc. Choose $\tau>\eta$ countable above all indices in this family. Each $a\in A_x$ is compatible with some member $b$ of the family. By \eqref{eq:overlap} their intersection contains a pair of index at least $\eta$, even if $a=b$. The pair belongs to $b$, so its index is below $\tau$, giving \eqref{eq:gap}.

To obtain \eqref{eq:overlap}, on $Y=\{a\in K:p\subseteq a\}$ let $a\,R_p\,b$ mean that $a\cup b\in K$ and $a\cap b=p$. Give $L$ the discrete topology and put $v(t,\xi)=(t,w_{t,\xi})$. The open graph $R$ on $L\times Z$ joining $(t,x)$ to $(s,y)$ when $t\ne s$ or $x\,G\,y$ satisfies
\[
 a\,R_p\,b\quad\Longleftrightarrow\quad
 v[a\setminus p]\times v[b\setminus p]\subseteq R .
\]
Irreflexivity excludes shared pairs outside $p$, and the cross edges give $a\cup b\in K$. By finiteness and openness, the two images then lie in finite unions $U,V$ of basic open sets with $U\times V\subseteq R$, allowing the empty union. The conditions $v[a\setminus p]\subseteq U$ and $v[b\setminus p]\subseteq V$ thus give a countable cover of $R_p$ by rectangles in $Y^2$.

Now take $T=\{(x,a)\in Z^d\times Y:x\in P_a^K(F)\}$. For $a\,R_p\,b$ both $P_a^K(F)$ and $P_b^K(F)$ lie in the independent set $P_{a\cup b}^K(F)$. Hence \Cref{lem:sections} applies to $T$ and $R_p$, and its countably many closures give \eqref{eq:overlap}.
\end{proof}

For the comparison of products let $Q$ be ccc and $F$ a $Q$-name as in \eqref{eq:trace}. A nice name for the basic boxes disjoint from $F$ (\Cref{sec:names}) gives a countable set $\mathcal C$ of pairs $(U,c)$ of basic boxes and conditions in $Q$ with
\begin{equation}\label{eq:open-code}
  1_Q\Vdash Z^d\setminus F
       =\bigcup\{U:(U,c)\in\mathcal C,\ c\in\dot G_Q\}.
\end{equation}
For a ground model point $x$, Boolean negation~\cite[Definitions~6.24 and~6.27]{GesNotes} gives
\begin{equation}\label{eq:complement}
 x\in P_a^Q(F)\quad\Longleftrightarrow\quad
 a\perp_Q c\ \text{ for every }(U,c)\in\mathcal C\text{ with }x\in U.
\end{equation}

Suppose $K'$ is obtained by restricting the domains $E_t$ in $K$. Then $a,c\in K'$ are compatible in either product exactly when $a\cup c\in K'$. If the same $\mathcal C$ satisfies \eqref{eq:open-code} in both products with all $c\in K'$, \eqref{eq:complement} gives the same set of points for each $a\in K'$.

\section{Proof of Lemma~\ref{lem:completion}}\label{sec:amalgamation}

We argue by induction on $\alpha$. The case $\alpha=0$ is immediate. Given $M,I,h$ and $p\leq h[I]$ as in \Cref{lem:completion}, we restore nodes by recursion on $\nu\in M\cap(\alpha+1)$.

Restoring nodes at $\beta>0$ may introduce a code $F$ at $\gamma>\beta$ where a tuple $z$ is already present. By induction at length $\gamma$ we obtain a permutation $u$. In the corresponding product, \Cref{lem:pair} gives an interval $[\eta,\tau)$ in which every condition forcing $z\in uF$ must use an index. Both $u$ and $\tau$ may depend on $(\gamma,F,z)$. We choose a single height $\zeta$ above all the bounds and a single permutation $\rho$ such that the new domains miss $[\eta,\zeta)$. In the codes in $M$ for open complements, the product conditions use only indices below $\eta=M\cap\omega_1$. This allows us to compare the two products by \eqref{eq:complement}.

\subsection{The recursion on \texorpdfstring{$\nu$}{ν}}

For $\nu\in M\cap(\alpha+1)$ put
\[
 J_\nu=I\cup D_{<\nu},\qquad J^\gamma_\nu=J_\nu\cap D_{<\gamma},
 \qquad h^\nu=h[J_\nu].
\]
Starting with $p_0=p\leq h^0$ and $\pi_0=\mathrm{id}$, we construct decreasing $p_\nu$ and permutations $\pi_\nu$ fixing $I$ pointwise such that
\begin{equation}\label{eq:cut}
 p_\nu\leq\pi_\nu h^\nu,\qquad
 \pi_\nu\restriction J_\xi=\pi_\xi\restriction J_\xi
                       \quad(\xi\in M\cap\nu).
\end{equation}

At a successor $\nu=\beta+1$ put $\sigma=\pi_\beta$. We shall choose $k\leq\sigma^{-1}p_\beta\leq h^\beta$ and a permutation $\rho$ fixing $J_\beta$ pointwise. At a nonzero limit $\nu$, the earlier actions agree on their common domains. Their union on $\bigcup_{\xi\in M\cap\nu}J_\xi$ extends to a permutation $\sigma$ fixing $I$, since it permutes an initial segment of stages and fixes the predecessors of every node in $I$. Take
\[
 k=\sigma^{-1}\Bigl(\bigwedge_{\xi\in M\cap\nu}p_\xi\Bigr),
 \qquad \rho=\mathrm{id}.
\]
In either case $k\leq h^\xi$ for every $\xi\in M\cap\nu$, by \eqref{eq:cut} and \Cref{lem:preparation}(iii).

We form $q\leq k$ by adjoining $\rho h^\nu$ at the heights of $k$ and closing the code families. At a limit, every nonempty stage $\beta<\nu$ of $h$ has been treated since $\beta+1\in M\cap\nu$. At $\nu=\beta+1$ with $\beta>0$, we must specify the partial sequences at the new nodes of $D(\beta)$.

At $\gamma\in M\cap[\nu,\alpha)$ only codes can be new, since $T_\gamma^{\rho h^\nu}=M\cap I\cap D(\gamma)$. Rule (i) already holds for these nodes. To prove (ii), assume inductively that
\begin{equation}\label{eq:step}
                  q\restriction\gamma\leq\rho(h^\nu\restriction\gamma).
\end{equation}
For $F\in M$ coding a member of $\mathcal I_d$ on $J^\gamma_\nu$, take $z=(w^k_{t_j,\xi_j})_{j\in d}$ with $t_j\in M\cap I\cap D(\gamma)$, $\xi_j\in E^k_{t_j}\setminus\eta$ and the pairs $(A_{t_j},\xi_j)$ distinct. We must show
\begin{equation}\label{eq:goal}
 q\restriction\gamma\Vdash_{C_\gamma} 1_{S_\gamma}\Vdash z\notin\rho F .
\end{equation}
The tuple $z$ is supported by $I\cap D_{<\gamma}$. By \Cref{lem:factor} we may check \eqref{eq:goal} on any downward closed set supporting $z$ and $\rho F$.

\subsection{Names on shorter initial segments}\label{sec:prefix}

For $\xi\in M\cap(\nu+1)$ write $B_\xi=S[J^\gamma_\xi]$. By \Cref{lem:preparation}(i)--(ii) the sequence $(g_i\restriction\gamma)_{i<\omega}$ meets every dense subset of $C_\gamma$ in $M$. Its union is $h\restriction\gamma$, and $h^\xi\restriction\gamma=(h\restriction\gamma)[J^\gamma_\xi]$. By induction at length $\gamma<\alpha$ with $J^\gamma_\xi\in M$ in place of $I$, we have for any permutation $\rho$
\begin{equation}\label{eq:prefix}
 \{u(h\restriction\gamma):u\restriction J^\gamma_\xi=\rho\restriction J^\gamma_\xi\}
 \quad\text{predense below }\rho(h^\xi\restriction\gamma),
\end{equation}
where $u$ ranges over permutations below $\gamma$. Suppose $h\restriction\gamma$ forces an assertion about names and codes that is invariant under renaming, with all parameters supported by $J^\gamma_\xi$. Each such $u$ agrees with $\rho$ on the parameters, so $u(h\restriction\gamma)$ forces the $\rho$-translate by symmetry~\cite[Lemma~2.4]{Kar19}. By \eqref{eq:prefix} the same holds below $\rho(h^\xi\restriction\gamma)$.

By \Cref{lem:factor} and \Cref{prop:ccc}, each $B_\xi$ is ccc. The maximum principle and \Cref{lem:preparation}(iv) supply ground model codes for names of closed independent sets and countable families of them. For parameters in $M$, we may choose the codes in $M$ so that $h\restriction\gamma$ forces the required representation. Indeed, by countable closure the conditions deciding such witnesses form a dense set in $M$. Some $g_i\restriction\gamma$ meets it, so elementarity gives witnesses in $M$.

Every such $B_\xi$-code $E\in M$ for a member of $\mathcal I_d$ occurs in $\mathcal F_\gamma^{h^\xi}$. Thus whenever $r\leq h^\xi$ and $z$ is as in \eqref{eq:goal} with $r$ in place of $k$, rule (ii) and completeness give
\begin{equation}\label{eq:earlier}
 r\restriction\gamma\Vdash_{C_\gamma}1_{B_\xi}\Vdash z\notin E .
\end{equation}

\subsection{Limit ordinals and Cohen coordinates}

At a nonzero limit $\nu$, fix $\gamma,F,z$ as in \eqref{eq:goal}. For each $\xi\in M\cap\nu$ choose in $M$ a $B_\xi$-code for $P_1^{B_\nu/G_{B_\xi}}(F)$ as in \eqref{eq:trace}. This representation holds below $q\restriction\gamma$ by \eqref{eq:prefix} at $\nu$ and \eqref{eq:step}, and $z$ avoids the set by \eqref{eq:earlier}.

Since $F\in M$ is countable, its nodes outside $I$ occur at stages in $M\cap\nu$. Thus $J_*=\bigcup_{\xi\in M\cap\nu}J_\xi^\gamma$ supports $F$ and $z$. If $b\in B_\nu$ forced $z\in F$, then $b\restriction J_*$ would still force it by \Cref{lem:factor}(ii). This restriction has finite support, so it lies in some $B_\xi$ and forces over $B_\xi$ that $z\in P_1^{B_\nu/G_{B_\xi}}(F)$ by quotient factorization~\cite[Section~2.3]{GS14}, a contradiction.

For $\nu=1$ take $k=p_0$ and $\rho=\mathrm{id}$. The nodes of $F$ outside $I$ form a countable set $L\in M$ of Cohen coordinates. The Cohen product on $L$ over $B_0$ in \eqref{eq:factor} is countable, so we can choose in $M$ the $B_0$-codes for the covering family of \Cref{sec:pair}. By \eqref{eq:prefix} at $\nu$ and \eqref{eq:step} this family covers every point of $F$ from the $B_0$-extension. Since $z$ is a $B_0$-name, \eqref{eq:earlier} gives \eqref{eq:goal}.

\Needspace{5\baselineskip}
\subsection{The case \texorpdfstring{$\nu=\beta+1$ with $\beta>0$}{ν = β + 1 with β > 0}}\label{sec:successor}

Suppose $r\leq\sigma^{-1}p_\beta$ and fix a triple $(\gamma,F,z)$ as in \eqref{eq:goal} with $r$ in place of $k$. Put
\[
 J=J^\gamma_\beta,\qquad B=B_\beta,\qquad
 L=\operatorname{supp}(F)\cap(D(\beta)\setminus I).
\]
As $r\restriction\gamma\leq h^\beta\restriction\gamma$, we may apply \eqref{eq:prefix} with $\xi=\beta$ and $\rho=\mathrm{id}$. Replacing the initial segment of $r$ by a common extension as in \Cref{lem:preparation}(i) gives $s\leq r$ and a permutation $u$ with
\begin{equation}\label{eq:reference}
 u\restriction J=\mathrm{id},\qquad
 s\restriction\gamma\leq u(h\restriction\gamma).
\end{equation}
Since $L\in M$ is countable, $L\subseteq M$. By \eqref{eq:factor}, $uF$ is a name over $B*\dot K^u$, where $K^u$ is the product on $u(L)$ with factors labeled by $L$. This iteration is ccc by completeness in $S_\gamma$, so $B$ forces that $K^u$ is ccc.

For each finite $a_0\subseteq L\times\eta$ we have $a_0\in M$. Since \eqref{eq:overlap} does not involve $\eta$, we may choose in $M$ the $B$-codes for $\Gamma(a_0,F)$ separately for each $a_0$. As $u$ fixes $J$, it fixes the codes. By \eqref{eq:reference} they give \eqref{eq:overlap} for $uF$ below $s\restriction\gamma$ with the same labels. The $B$-name $z$ avoids these sets by \eqref{eq:earlier}. Applying \Cref{lem:pair} and bounding the resulting ordinal name by the ccc of $B$~\cite[Lemma~8.3]{GesNotes}, we may strengthen $s$ so that $s\restriction\gamma$ forces, for a fixed $\eta<\tau<\omega_1$,
\begin{equation}\label{eq:ubound}
 1_B\Vdash(\forall a\in K^u)\
   \bigl(z\in P_a^{K^u}(uF)\ \Longrightarrow\
            a\cap(L\times[\eta,\tau))\ne\varnothing\bigr).
\end{equation}

Deciding a bound can add tuples at other stages. Starting at $r_0=\sigma^{-1}p_\beta$, we index the triples first appearing in each $r_i$ by distinct $j<\omega$, since $M$ and $r_i$ are countable. At step $n$ we strengthen $r_n$ successively for the triples with $i+j=n$ as in \eqref{eq:reference} and \eqref{eq:ubound}. We obtain $r_{n+1}$ by raising the height at $\beta$ above $\ell_\beta^{r_n}$ and these bounds without enlarging the domains. By \Cref{lem:preparation}(iii) we may take
\[
 k=\bigwedge_{n<\omega}r_n,\qquad
 \zeta=\ell_\beta^k=\sup_{n<\omega}\ell_\beta^{r_n}.
\]
Every finite tuple in $k$ occurs in some $r_i$. Thus for each triple in $k$ we have a permutation $u$ satisfying \eqref{eq:reference} with $s=k$, and $k\restriction\gamma$ forces \eqref{eq:ubound} with a bound $\tau<\zeta$.

For each $t\in M\cap(D(\beta)\setminus I)$ the set $D_\beta(A_t)$ has size $\aleph_1$ and misses $I$. As $T_\beta^k$ is countable, we can choose a permutation $\rho$ fixing $J_\beta$ pointwise with $\rho(t)\in D_\beta(A_t)\setminus T_\beta^k$ for all such $t$. At height $\ell_\beta^q=\zeta$ put
\begin{equation}\label{eq:blank}
             E^q_{\rho(t)}=E^h_t\subseteq\eta,\qquad
             w^q_{\rho(t),\xi}=w^h_{t,\xi}\quad(\xi\in E^h_t).
\end{equation}
This defines $q\leq k$ without changing heights. At $\beta$ we have $k\restriction\beta\leq h\restriction\beta$ and $\mathcal F_\beta^{h^\beta}=\mathcal F_\beta^{h^\nu}$. Each new domain misses $[\eta,\zeta)$ and no node in $I\cap D(\beta)$ has the same predecessors as a new node. Thus both rules for $\rho h^\nu$ at $\beta$ follow from $k\leq h^\beta$.

Fix a triple $(\gamma,F,z)$ in $k$ with its $u,\tau$ and assume \eqref{eq:step}. For $t\in L$ both $u$ and $\rho$ fix $A_t$ pointwise, so $u(t),\rho(t)\in D_\beta(A_t)$. By \eqref{eq:reference} and \eqref{eq:blank}, $q\restriction\gamma$ forces
\[
   w_{u(t)}\restriction\eta=w_{\rho(t)}\restriction\eta=w^h_t .
\]
Since $u(t)\in T_\beta^k$ by \eqref{eq:reference}, both nodes lie in $T_\beta^q$ at height $\zeta$. Thus the sequences agree from $\zeta$ onward by rule (i) (\Cref{fig:blank-interval}).

\begin{figure}[!ht]
\centering
\includegraphics[width=.90\linewidth]{oca-blank-interval.pdf}
\caption{For the fixed triple, every condition in $K^u$ forcing $z\in uF$ uses an index in $[\eta,\tau)$. For every $t\in L$, the domain $E_{\rho(t)}$ misses the larger interval $[\eta,\zeta)$.}
\label{fig:blank-interval}
\end{figure}

Consequently $E_{\rho(t)}=E_{u(t)}\setminus[\eta,\zeta)$ and the sequences agree on $E_{\rho(t)}$. In the $B$-extension, indexing both products by $L$, we obtain from \eqref{eq:cliques}
\[
             K^\rho=\{a\in K^u:a\cap(L\times[\eta,\zeta))=\varnothing\}.
\]

For the iteration $B*\dot K$ of \eqref{eq:factor}, choose $\mathcal C\in M$ so that $h\restriction\gamma$ forces \eqref{eq:open-code} for $F$. We may take the conditions in $\mathcal C$ to be pairs $(b,c)$ with $c$ a finite subset of $L\times\omega_1$. Since $\mathcal C$ is countable, $\mathcal C\subseteq M$, so in fact $c\subseteq L\times\eta$.

Both $\mathcal C$ and $F$ are supported by $J\cup L\subseteq J^\gamma_\nu$. By \eqref{eq:reference} for $u$, and by \eqref{eq:prefix} at $\nu$ and \eqref{eq:step} for $\rho$, the translated codes represent the complements of $uF$ and $\rho F$. Both maps fix $J$, so with the factors indexed by $L$ the two codes give the same set in the $B$-extension~\cite[Definition~7.1]{Kar19}
\[
         \{(U,c):(U,(b,c))\in\mathcal C,\ b\in G_B\}.
\]
Each such $c$ belongs to both products since $c\subseteq L\times\eta$. For $a\in K^\rho$ we have $a\cup c\in K^\rho$ if and only if $a\cup c\in K^u$. Hence \eqref{eq:complement} gives
\begin{equation}\label{eq:retained}
              P_a^{K^\rho}(\rho F)=P_a^{K^u}(uF)\qquad(a\in K^\rho).
\end{equation}
By \eqref{eq:ubound} the right side of \eqref{eq:retained} cannot contain $z$, since $a$ uses no index in $[\eta,\tau)\subseteq[\eta,\zeta)$. This proves \eqref{eq:goal} by \eqref{eq:factor} and completeness.

In each case $q\leq k,\rho h^\nu$, so $p_\nu=\sigma q$ and $\pi_\nu=\sigma\rho$ satisfy \eqref{eq:cut}. At $\nu=\alpha$ we have $h^\alpha=h$, proving \Cref{lem:completion} and completing the proof of \Cref{prop:one}.\hfill$\square$

\subsection*{AI Declaration}
The proof was discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\Needspace{10\baselineskip}
\begingroup
\small
\bibliographystyle{alpha}
\bibliography{oca}
\endgroup
\end{document}